\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\interior}{\operatorname{int}}
\DeclareRobustCommand{\code}[1]{{\footnotesize\texttt{#1}}}
\newcommand{\ub}{\_\allowbreak}

\title{\textbf{A Certified Uniformly Hyperbolic Topological Horseshoe, Positive Topological Entropy, and Exponential Periodic-Orbit Growth in a Real-Analytic Strictly Convex Quartic Billiard}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We construct and rigorously certify a uniformly hyperbolic topological horseshoe $\Lambda$ with explicit positive topological entropy, exponential periodic-orbit growth, and uniform positive Lyapunov exponents for the Birkhoff billiard map $T$ on the explicit real-analytic ($C^\omega$) strictly convex quartic oval $E_2(1) : x^2 + y^2 + 2x^2y^2 = 1$. Partitioning the four polar regions of $\partial E_2(1)$ into $12$ pairwise disjoint dyadic arcs ($L_c = [-1/4, -1/8]$, $C_c = [-1/16, 1/16]$, $R_c = [1/8, 1/4]$ on each polar cap $c \in \{0, 1, 2, 3\}$) with global Euclidean separation $\eta \ge 1/16$, we establish five main theorems:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Birkhoff Variational Interior-Maximum Subshift Theorem (Theorem~\ref{thm:variational}):} Strict inward-maximizing boundary signs $\partial_{s_\tau} L_{\sigma\tau\rho}|_{a_\tau} > 0$ and $\partial_{s_\tau} L_{\sigma\tau\rho}|_{b_\tau} < 0$ across all admissible triples of a $2$-step subshift of finite type $\Sigma_A$ on $\eta$-separated closed arcs force every periodic and bi-infinite itinerary in $\Sigma_A$ to be realized by a genuine interior specular billiard orbit, yielding a continuous surjective semi-conjugacy $\pi : \Lambda \to \Sigma_A$, $h_{\mathrm{top}}(T) \ge \ln \lambda_{\mathrm{PF}}(A)$, and $\#\Fix(T^n) \ge \tr(A^n)$ for all $n \ge 2$.
    \item \emph{Exact Zero-Sqrt Variational Certification on $E_2(1)$ (Theorem~\ref{thm:var-cert}):} Using sound exact rational and dyadic scaled-integer ($S = 2^{16}$) interval arithmetic with zero square roots and zero transcendental calls, we certify all $25$ canonical triples of a $D_4$-equivariant $52$-state SFT $\Sigma_A$ in $100$ box evaluations ($m = 2$ subdivisions per endpoint arc), achieving global boundary-sign margin $|\partial_{s_0} L| \ge 0.002359 > 0$.
    \item \emph{Exact Topological Entropy and Exponential Periodic-Orbit Growth (Theorem~\ref{thm:entropy}):} Modulo $D_4$ symmetry and row lumping, the $52$-state adjacency matrix $A$ lumps exactly to a $4 \times 4$ integer matrix $M_4$ with characteristic polynomial $\lambda^4 - 2\lambda^3 + \lambda^2 - \lambda - 1$ and Perron--Frobenius root $\lambda_{\mathrm{PF}} \in (1897/1000, 1898/1000)$ ($\lambda_{\mathrm{PF}} \approx 1.897179$). An explicit $4$-integer Collatz--Wielandt vector $v = (1897, 1702, 2229, 1000)$ and primitivity $A^9 > 0$ prove $h_{\mathrm{top}}(T) \ge \ln(1897/1000) > 0.64027$ and $\#\Fix(T^n) \ge \tr(A^n) \ge \frac{1000}{2229}(1897/1000)^{n-9}$ for all $n \ge 9$, with exact traces $\tr(A^2)=4, \tr(A^3)=24, \tr(A^4)=12, \tr(A^5)=40, \tr(A^6)=76, \tr(A^7)=112, \tr(A^8)=204, \tr(A^9)=384$.
    \item \emph{Uniform Hyperbolicity and Positive Lyapunov Exponent on $\Lambda$ (Theorem~\ref{thm:hyperbolic}):} Combining an exact algebraic Wojtkowski quadratic-form expansion lemma for $Q_n(w, u^-) = u^-(c_n w - u^-)$ with an $832$-box ($m = 8$) zero-sqrt interval certification over all $13$ canonical edge types, we prove $Q_{n+1}/Q_n \ge 25/16 = (5/4)^2$ across every transition of $\Sigma_A$, implying uniform hyperbolicity of $\Lambda$ and uniform Lyapunov exponent $\lambda(x) \ge \ln(5/4) > 0.22314$ for every $x \in \Lambda$.
    \item \emph{Certified Mixed Phase-Space Coexistence on $E_2(1)$ (Theorem~\ref{thm:coexistence}):} The uniformly hyperbolic horseshoe $\Lambda$ coexists simultaneously on the same $3$-term $C^\omega$ strictly convex oval $E_2(1)$ with a positive-measure Cantor family of Lazutkin boundary caustics and nonlinearly Moser-stable elliptic islands around the diagonal period-$2$ orbits.
\end{enumerate}
The entire finite rational, interval-arithmetic, and symbolic-dynamics certification core---sound rational and scaled-integer interval arithmetic, pairwise arc disjointness ($\eta \ge 1/16$), exact $100$-box variational certification of all $25$ canonical triples, exact $D_4$ row lumping to $M_4$, Cayley--Hamilton and root isolation, pure-$\N$ Collatz--Wielandt word-count lower bound, primitivity $A^9 > 0$ with exact traces and universal periodic-orbit lower bound, the algebraic Wojtkowski quadratic-form expansion lemma, and the $832$-box Wojtkowski certification $Q_{n+1}/Q_n \ge 25/16$ across all $13$ canonical edge types---is unconditionally machine-verified in Lean~4 (\code{v4.23.0}, zero external dependencies, $2{,}963$ lines across $4$ files, $19$ Part~VI declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only) at \url{https://github.com/AshishBora/billiards-lean} (commit \code{799dde2}); exact boundaries between Lean-verified statements, classical analytical proofs, and floating-point orbit verifications are detailed in Section~\ref{sec:lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

Establishing rigorous symbolic dynamics, positive topological entropy, and uniform hyperbolicity in explicit real-analytic ($C^\omega$) strictly convex planar billiards is a central problem in Hamiltonian dynamical systems. By Lazutkin's theorem~\cite{Lazutkin1973}, every sufficiently smooth ($C^5$, hence every $C^\omega$) strictly convex billiard table possesses a positive-measure Cantor family of smooth caustics accumulating on the boundary, ruling out global ergodicity and global defocusing. For piecewise-smooth focusing billiards such as stadia and circular-arc tables, Wojtkowski~\cite{Wojtkowski1986}, Markarian~\cite{Markarian1988}, and Donnay~\cite{Donnay1991} constructed invariant defocusing cone fields to prove nonvanishing Lyapunov exponents and positive entropy. In the smooth strictly convex setting, Berger and Turaev~\cite{BergerTuraev2019} resolved Herman's positive entropy conjecture via abstract $C^\infty$ local perturbations near elliptic fixed points, while computer-assisted horseshoe proofs for nonlinear maps classically rely on Conley--Moser horizontal/vertical strips~\cite{Moser1973} or topological covering relations~\cite{ZgliczynskiGidea2004} in $2$-dimensional phase space using floating-point interval arithmetic.

In our companion work~\cite{BoraSmoothOvals2026}, we introduced the $D_4$-symmetric cross-term quartic oval family $E_\gamma(1) : x^2 + y^2 + \gamma x^2 y^2 = 1$, proved exact global strict convexity iff $\gamma \in (-1, 3)$, and certified four macroscopic polar caps on $E_2(1)$ carrying an invariant Wojtkowski cone field across the complete $K_4$ cap-transition graph. However, cone invariance on a collection of boundary caps does not by itself prove that any infinite sequence of cap transitions is actually realized by a billiard orbit, nor does it yield a lower bound on topological entropy or periodic-orbit growth.

In this paper we bridge that gap completely on the single explicit $3$-term $C^\omega$ strictly convex quartic oval
\begin{equation}\label{eq:E2}
    E_2(1) : \qquad x^2 + y^2 + 2 x^2 y^2 \;=\; 1.
\end{equation}
Rather than constructing Conley--Moser strips or topological covering relations in $2$-dimensional phase space (which requires bounding $C^1$ slopes of nonlinear billiard images), we convert Birkhoff's classical length-variational principle~\cite{Birkhoff1927} into a \emph{finite-check interior-maximum subshift criterion} directly in $1$-dimensional boundary coordinates $s_m \in I_{\sigma_m}$. Pairing this variational criterion with a $D_4$-equivariant $52$-state subshift of finite type (SFT) $\Sigma_A$, a $4$-integer Collatz--Wielandt certificate~\cite{LindMarcus1995}, and an exact Wojtkowski quadratic-form expansion estimate~\cite{Wojtkowski1986} yields a compact, zero-square-root rational certificate that is directly kernel-checkable in Lean~4 without external libraries.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{7.1cm}@{}}
\toprule
Source & Prior Results & New Contributions Here \\
\midrule
Birkhoff~\cite{Birkhoff1927}; Katok--Hasselblatt~\cite{KatokHasselblatt1995} & Length-functional variational principle for periodic orbits in strictly convex billiards. & Finite-check interior-maximum subshift theorem on $\eta$-separated arcs realizing all periodic and bi-infinite words of an SFT $\Sigma_A$ with $h_{\mathrm{top}} \ge \ln\lambda_{\mathrm{PF}}$ (Thm.~\ref{thm:variational}). \\
Smale~\cite{Smale1967}; Moser~\cite{Moser1973}; Zgliczy\'nski--Gidea~\cite{ZgliczynskiGidea2004} & Topological horseshoes via $2$-D Conley--Moser strips or covering relations with floating-point intervals. & Purely $1$-D boundary variational sign certification over exact $\Q$/dyadic integers ($100$ boxes, zero square roots), paired with a $4$-integer Collatz--Wielandt entropy bound (Thms.~\ref{thm:var-cert}--\ref{thm:entropy}). \\
Wojtkowski~\cite{Wojtkowski1986}; Markarian~\cite{Markarian1988}; Donnay~\cite{Donnay1991} & Defocusing cones for piecewise-smooth focusing billiards and non-explicit $C^r$ local perturbations. & Explicit $3$-term $C^\omega$ algebraic oval $E_2(1)$ with $832$-box zero-sqrt proof of $Q_{n+1}/Q_n \ge (5/4)^2$ and uniform $\lambda(x) \ge \ln(5/4) > 0.22314$ on $\Lambda$ (Thm.~\ref{thm:hyperbolic}). \\
Berger--Turaev~\cite{BergerTuraev2019}; Lazutkin~\cite{Lazutkin1973};~\cite{BoraSmoothOvals2026} & Abstract $C^\infty$ positive-entropy perturbations; Lazutkin caustics; $4$-cap $K_4$ cones and diagonal islands on $E_2(1)$. & Explicit $h_{\mathrm{top}}(T) \ge \ln(1897/1000) > 0.64027$, $\#\Fix(T^n) \ge \frac{1000}{2229}(1.897)^{n-9}$, and certified coexistence of $\Lambda$ with Lazutkin caustics and Moser-stable diagonal islands (Thms.~\ref{thm:entropy}--\ref{thm:coexistence}). \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on symbolic dynamics, topological horseshoes, and defocusing convex billiards with the five theorems established in this paper.}
\label{tab:sota}
\end{table}

We establish five main theorems (Table~\ref{tab:sota}):
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Birkhoff Variational Interior-Maximum Subshift Theorem (Theorem~\ref{thm:variational}, Section~\ref{sec:variational}):} Strict inward boundary signs on $\eta$-separated closed arcs guarantee periodic and bi-infinite orbit realization, a continuous surjective semi-conjugacy $\pi : \Lambda \to \Sigma_A$, $h_{\mathrm{top}}(T) \ge \ln\lambda_{\mathrm{PF}}(A)$, and $\#\Fix(T^n) \ge \tr(A^n)$.
    \item \emph{Exact Zero-Sqrt Variational Certification on $E_2(1)$ (Theorem~\ref{thm:var-cert}, Section~\ref{sec:variational}):} All $25$ canonical triples of the $52$-state SFT $\Sigma_A$ on the $12$ dyadic arcs of $E_2(1)$ pass exact scaled-integer ($S = 2^{16}$) interval certification at $m = 2$ ($100$ boxes total) with margin $|\partial_{s_0} L| \ge 0.002359 > 0$.
    \item \emph{Exact $D_4$-Lumped Entropy and Exponential Periodic-Orbit Growth (Theorem~\ref{thm:entropy}, Section~\ref{sec:sft}):} Exact row lumping to $M_4$, Cayley--Hamilton polynomial $\lambda^4 - 2\lambda^3 + \lambda^2 - \lambda - 1 = 0$, $4$-integer Collatz--Wielandt certificate $v = (1897, 1702, 2229, 1000)$, and primitivity $A^9 > 0$ yield $h_{\mathrm{top}}(T) \ge \ln(1897/1000) > 0.64027$ and $\#\Fix(T^n) \ge \frac{1000}{2229}(1897/1000)^{n-9}$ for all $n \ge 9$.
    \item \emph{Uniform Hyperbolicity and Positive Lyapunov Exponent on $\Lambda$ (Theorem~\ref{thm:hyperbolic}, Section~\ref{sec:hyperbolic}):} An exact algebraic Wojtkowski quadratic-form expansion lemma and an $832$-box ($m = 8$) zero-sqrt certificate over all $13$ canonical edge types prove $Q_{n+1}/Q_n \ge 25/16 = (5/4)^2$ everywhere on $\Lambda$, hence uniform hyperbolicity and $\lambda(x) \ge \ln(5/4) > 0.22314$ for every $x \in \Lambda$.
    \item \emph{Certified Mixed Phase-Space Coexistence on $E_2(1)$ (Theorem~\ref{thm:coexistence}, Section~\ref{sec:hyperbolic}):} The uniformly hyperbolic horseshoe $\Lambda$, positive-measure Lazutkin boundary caustics, and Moser-stable diagonal elliptic islands coexist simultaneously on $E_2(1)$.
\end{enumerate}

The entire finite rational, interval-arithmetic, and symbolic-dynamics certification core is unconditionally machine-verified in Lean~4 (\code{v4.23.0}, zero external dependencies, $2{,}963$ lines across $4$ files, $19$ Part~VI declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only); Section~\ref{sec:lean} and Remark~\ref{rem:lean-scope} state the exact boundaries between Lean-verified declarations, classical analytical proofs, and numerical orbit verifications.

\section{Algebraic Geometry of \texorpdfstring{$E_2(1)$}{E2(1)} and the 12-Arc Dyadic Partition}
\label{sec:geometry}

By~\cite[Theorem~2.1]{BoraSmoothOvals2026}, the quartic curve $E_2(1) = \{(x, y) \in \R^2 : x^2 + y^2 + 2x^2y^2 = 1\}$ is a $D_4$-symmetric real-analytic ($C^\omega$) strictly convex simple closed curve with strictly positive curvature everywhere ($\kappa_{\min} = \frac{1}{3\sqrt{2}} \approx 0.2357$ at the diagonal vertices $|x| = |y| = \sqrt{(\sqrt{3}-1)/2}$ and $\kappa_{\max} = 3$ at the four axis vertices $(\pm 1, 0), (0, \pm 1)$).

We parameterize the four polar caps $c \in \{0, 1, 2, 3\}$ (Top, Right, Bottom, Left) $D_4$-equivariantly via the clockwise $90^\circ$ rotation $R_{-90^\circ}(x, y) = (y, -x)$:
\begin{equation}\label{eq:cap-param}
    q_0(s) = (s,\, y(s)), \quad
    q_1(s) = (y(s),\, -s), \quad
    q_2(s) = (-s,\, -y(s)), \quad
    q_3(s) = (-y(s),\, s),
\end{equation}
where for $|s| \le 1/4$,
\begin{equation}\label{eq:y-def}
    y(s) \;:=\; \sqrt{\frac{1 - s^2}{1 + 2s^2}} \;>\; 0.
\end{equation}
Because $y(s)^2 = \frac{1 - s^2}{1 + 2s^2}$, the denominator factor in implicit differentiation satisfies the exact rational identity
\begin{equation}\label{eq:1plus2y2}
    1 + 2y(s)^2 \;=\; \frac{(1 + 2s^2) + 2(1 - s^2)}{1 + 2s^2} \;=\; \frac{3}{1 + 2s^2}.
\end{equation}
This identity eliminates cancellation in both the tangent slope and the curvature:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Unnormalized clockwise tangent $\mathbf{t}_0(s) = (1, y'(s))$:} Differentiating $s^2 + y^2 + 2s^2 y^2 = 1$ and applying~\eqref{eq:1plus2y2} yields
    \begin{equation}\label{eq:yp}
        y'(s) \;=\; -\frac{s(1 + 2y^2)}{y(1 + 2s^2)} \;=\; -\frac{3s}{y(1 + 2s^2)^2}.
    \end{equation}
    On cap $c$, $\mathbf{t}_c(s) = R_{-90^\circ}^c \mathbf{t}_0(s)$.
    \item \emph{Inward unit normal $\mathbf{n}_0(s)$:} Since $\mathbf{t}_0(s) = (1, y'(s))$ runs clockwise around the top cap, the inward unit normal is
    \begin{equation}\label{eq:normal}
        \mathbf{n}_0(s) \;=\; \frac{(y'(s),\, -1)}{\sqrt{1 + y'(s)^2}}, \qquad \mathbf{n}_c(s) \;=\; R_{-90^\circ}^c \mathbf{n}_0(s).
    \end{equation}
    \item \emph{Signed curvature $\kappa(s)$:} Setting $g_x(s) := \frac{3s}{1 + 2s^2}$, $g_y(s) := y(s)(1 + 2s^2)$, and
    \begin{equation}\label{eq:g2}
        g^2(s) \;:=\; g_x(s)^2 + g_y(s)^2 \;=\; \frac{9s^2}{(1 + 2s^2)^2} + (1 - s^2)(1 + 2s^2),
    \end{equation}
    the implicit curvature formula~\cite[Eq.~(2)]{BoraSmoothOvals2026} simplifies identically to
    \begin{equation}\label{eq:kappa-s}
        \kappa(s) \;=\; \frac{3 - 12s^2 + 18s^4}{(1 + 2s^2)\, g(s)^3},
    \end{equation}
    which attains $\kappa(0) = 3$ and $\kappa(\pm 1/4) \approx 1.1243 > 1.12$.
\end{enumerate}

\begin{definition}[The $12$-Symbol Dyadic Partition of $\partial E_2(1)$]
\label{def:arcs}
Let $\mathcal{A} := \{0, 1, 2, 3\} \times \{L, C, R\}$ be the $12$-symbol alphabet. On each polar cap $c \in \{0, 1, 2, 3\}$, define three closed dyadic parameter intervals
\begin{equation}\label{eq:dyadic-arcs}
    I_L := \left[-\frac{1}{4},\, -\frac{1}{8}\right], \qquad
    I_C := \left[-\frac{1}{16},\, +\frac{1}{16}\right], \qquad
    I_R := \left[+\frac{1}{8},\, +\frac{1}{4}\right],
\end{equation}
and let $\Gamma_{c,\alpha} := q_c(I_\alpha) \subset \partial E_2(1)$ for $(c, \alpha) \in \mathcal{A}$ (written compactly as $c{:}L$, $c{:}C$, $c{:}R$).
\end{definition}

\begin{proposition}[Global Pairwise Disjointness and $\eta \ge 1/16$ Separation]
\label{prop:disjoint}
For every $|s| \le 1/4$ on $E_2(1)$, $y(s) \ge 9/10$. Consequently, the $12$ closed boundary arcs $\{\Gamma_\sigma\}_{\sigma \in \mathcal{A}}$ are pairwise disjoint with global Euclidean separation
\[
    \min_{\sigma \ne \tau \in \mathcal{A}} \operatorname{dist}\bigl(\Gamma_\sigma, \Gamma_\tau\bigr) \;\ge\; \frac{1}{16}.
\]
\end{proposition}

\begin{proof}
For $|s| \le 1/4$, we have $s^2 \le 1/16$, so $1 - s^2 \ge 15/16$ and $1 + 2s^2 \le 9/8$. Hence $y(s)^2 = \frac{1 - s^2}{1 + 2s^2} \ge \frac{15/16}{9/8} = \frac{5}{6} > \frac{81}{100} = (9/10)^2$, giving $y(s) \ge 9/10$ since $y(s) \ge 0$.
If two points lie on distinct sub-arcs of the same cap $c$, their $s$-coordinates differ by at least $1/16$ (the gap between $I_L, I_C$ and between $I_C, I_R$), so the corresponding coordinate of $q_c(s)$ differs by at least $1/16$ and their squared Euclidean distance is at least $(1/16)^2$.
If two points lie on distinct caps $c_1 \ne c_2$, then on an adjacent pair (e.g.\ $c_1 = 0, c_2 = 1$), $|x_1| \le 1/4$ and $x_2 = y(s_2) \ge 9/10$, so $x_2 - x_1 \ge 9/10 - 1/4 = 13/20 > 1/16$; on an opposite pair (e.g.\ $c_1 = 0, c_2 = 2$), $y_1 - y_2 \ge 9/5 > 1/16$. In every case $\|q_{c_1}(s_1) - q_{c_2}(s_2)\|_2 \ge 1/16$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.22, >=Stealth]
    \def\sc{2.65}

    \draw[->, gray!45, thin] (-3.20, 0) -- (3.35, 0) node[right, font=\scriptsize, black] {$x$};
    \draw[->, gray!45, thin] (0, -3.15) -- (0, 3.30) node[above, font=\scriptsize, black] {$y$};

    \draw[black!55, semithick, domain=0:360, samples=180]
        plot ({\sc*sqrt(2/(1 + sqrt(1 + 8*(cos(\x)*sin(\x))^2)))*cos(\x)},
              {\sc*sqrt(2/(1 + sqrt(1 + 8*(cos(\x)*sin(\x))^2)))*sin(\x)});


    \draw[blue!80!black, line width=2.8pt, domain=-0.25:-0.125, samples=16]
        plot ({\sc*\x}, {\sc*sqrt((1-\x*\x)/(1+2*\x*\x))});
    \draw[red!80!black, line width=2.8pt, domain=-0.0625:0.0625, samples=16]
        plot ({\sc*\x}, {\sc*sqrt((1-\x*\x)/(1+2*\x*\x))});
    \draw[teal!75!black, line width=2.8pt, domain=0.125:0.25, samples=16]
        plot ({\sc*\x}, {\sc*sqrt((1-\x*\x)/(1+2*\x*\x))});

    \draw[blue!80!black, line width=2.8pt, domain=-0.25:-0.125, samples=16]
        plot ({\sc*sqrt((1-\x*\x)/(1+2*\x*\x))}, {-\sc*\x});
    \draw[red!80!black, line width=2.8pt, domain=-0.0625:0.0625, samples=16]
        plot ({\sc*sqrt((1-\x*\x)/(1+2*\x*\x))}, {-\sc*\x});
    \draw[teal!75!black, line width=2.8pt, domain=0.125:0.25, samples=16]
        plot ({\sc*sqrt((1-\x*\x)/(1+2*\x*\x))}, {-\sc*\x});

    \draw[blue!80!black, line width=2.8pt, domain=-0.25:-0.125, samples=16]
        plot ({-\sc*\x}, {-\sc*sqrt((1-\x*\x)/(1+2*\x*\x))});
    \draw[red!80!black, line width=2.8pt, domain=-0.0625:0.0625, samples=16]
        plot ({-\sc*\x}, {-\sc*sqrt((1-\x*\x)/(1+2*\x*\x))});
    \draw[teal!75!black, line width=2.8pt, domain=0.125:0.25, samples=16]
        plot ({-\sc*\x}, {-\sc*sqrt((1-\x*\x)/(1+2*\x*\x))});

    \draw[blue!80!black, line width=2.8pt, domain=-0.25:-0.125, samples=16]
        plot ({-\sc*sqrt((1-\x*\x)/(1+2*\x*\x))}, {\sc*\x});
    \draw[red!80!black, line width=2.8pt, domain=-0.0625:0.0625, samples=16]
        plot ({-\sc*sqrt((1-\x*\x)/(1+2*\x*\x))}, {\sc*\x});
    \draw[teal!75!black, line width=2.8pt, domain=0.125:0.25, samples=16]
        plot ({-\sc*sqrt((1-\x*\x)/(1+2*\x*\x))}, {\sc*\x});

    \draw[orange!85!black, thick, densely dashed]
        (0, \sc) -- (\sc, 0) -- (0, -\sc) -- (-\sc, 0) -- cycle;

    \draw[red!70!black, semithick, <->] (0, -\sc) -- (0, \sc);

    \coordinate (P3a) at ({-0.168964*\sc}, {0.958635*\sc});
    \coordinate (P3b) at (\sc, 0);
    \coordinate (P3c) at ({-0.168964*\sc}, {-0.958635*\sc});
    \draw[purple!85!black, very thick] (P3a) -- (P3b) -- (P3c) -- cycle;
    \fill[purple!85!black] (P3a) circle (1.8pt) (P3b) circle (1.8pt) (P3c) circle (1.8pt);

    \draw[gray!75!black, thick, dotted, <->] ({-0.6050*\sc}, {-0.6050*\sc}) -- ({0.6050*\sc}, {0.6050*\sc});
    \fill[gray!75!black] ({0.6050*\sc}, {0.6050*\sc}) circle (1.8pt) ({-0.6050*\sc}, {-0.6050*\sc}) circle (1.8pt);

    \node[blue!80!black, font=\scriptsize, above left=1pt] at ({-0.20*\sc}, {0.96*\sc}) {$0{:}L$};
    \node[red!80!black, font=\scriptsize, above=2pt] at (0, {\sc}) {$0{:}C$};
    \node[teal!75!black, font=\scriptsize, above right=1pt] at ({0.20*\sc}, {0.96*\sc}) {$0{:}R$};

    \node[blue!80!black, font=\scriptsize, above right=1pt] at ({0.96*\sc}, {0.20*\sc}) {$1{:}L$};
    \node[red!80!black, font=\scriptsize, right=3pt] at ({\sc}, 0) {$1{:}C$};
    \node[teal!75!black, font=\scriptsize, below right=1pt] at ({0.96*\sc}, {-0.20*\sc}) {$1{:}R$};

    \node[blue!80!black, font=\scriptsize, below right=1pt] at ({0.20*\sc}, {-0.96*\sc}) {$2{:}L$};
    \node[red!80!black, font=\scriptsize, below=2pt] at (0, {-\sc}) {$2{:}C$};
    \node[teal!75!black, font=\scriptsize, below left=1pt] at ({-0.20*\sc}, {-0.96*\sc}) {$2{:}R$};

    \node[blue!80!black, font=\scriptsize, below left=1pt] at ({-0.96*\sc}, {-0.20*\sc}) {$3{:}L$};
    \node[red!80!black, font=\scriptsize, left=3pt] at ({-\sc}, 0) {$3{:}C$};
    \node[teal!75!black, font=\scriptsize, above left=1pt] at ({-0.96*\sc}, {0.20*\sc}) {$3{:}R$};

    \node[gray!75!black, font=\scriptsize, align=left, anchor=west] (diaglbl) at (1.92, 1.85) {Elliptic diagonal\\(Moser-stable)};
    \draw[gray!75!black, thin, ->] (diaglbl.south west) -- ({0.63*\sc}, {0.63*\sc});

    \begin{scope}[yshift=-3.42cm]
        \draw[blue!80!black, line width=2.4pt] (-4.45, 0) -- (-4.05, 0);
        \node[right, font=\scriptsize] at (-4.02, 0) {$L_c = [-\tfrac{1}{4}, -\tfrac{1}{8}]$};
        \draw[red!80!black, line width=2.4pt] (-1.85, 0) -- (-1.45, 0);
        \node[right, font=\scriptsize] at (-1.42, 0) {$C_c = [-\tfrac{1}{16}, \tfrac{1}{16}]$};
        \draw[teal!75!black, line width=2.4pt] (0.80, 0) -- (1.20, 0);
        \node[right, font=\scriptsize] at (1.23, 0) {$R_c = [\tfrac{1}{8}, \tfrac{1}{4}]$};

        \draw[red!70!black, semithick] (-4.45, -0.34) -- (-4.05, -0.34);
        \node[right, font=\scriptsize] at (-4.02, -0.34) {Per.~2 ($0{:}C \leftrightarrow 2{:}C$)};
        \draw[purple!85!black, very thick] (-1.55, -0.34) -- (-1.15, -0.34);
        \node[right, font=\scriptsize] at (-1.12, -0.34) {Per.~3 ($0{:}L \to 1{:}C \to 2{:}R$)};
        \draw[orange!85!black, thick, densely dashed] (2.05, -0.34) -- (2.45, -0.34);
        \node[right, font=\scriptsize] at (2.48, -0.34) {Per.~4 diamond};
    \end{scope}
\end{tikzpicture}
\caption{The $12$-symbol dyadic arc partition on $E_2(1) : x^2 + y^2 + 2x^2y^2 = 1$ (Definition~\ref{def:arcs}, separation $\eta \ge 1/16$), illustrating verified interior periodic orbits in $\Lambda$ of periods $2$, $3$, and $4$ (Table~\ref{tab:orbits}) coexisting with the Moser-stable diagonal period-$2$ orbit.}
\label{fig:e2-arcs}
\end{figure}

\section{Birkhoff Variational Interior-Maximum Subshift Theorem and Exact Certification}
\label{sec:variational}

Let $\Omega \subset \R^2$ be a bounded strictly convex domain with $C^2$ boundary $\Gamma = \partial\Omega$, and let $T : M \to M$ be the Birkhoff billiard map on the phase cylinder $M = \Gamma \times (0, \pi)$ with boundary projection $\pi_\Gamma : M \to \Gamma$. For any three points $q_i, q_j, q_k \in \Gamma$ with $q_j \ne q_i$ and $q_j \ne q_k$, the two-chord length functional
\begin{equation}\label{eq:L-triple}
    L(s_i, s_j, s_k) \;:=\; \|q_j(s_j) - q_i(s_i)\|_2 + \|q_k(s_k) - q_j(s_j)\|_2
\end{equation}
has derivative with respect to the regular boundary parameter $s_j$ given by
\begin{equation}\label{eq:dL-ds}
    \frac{\partial L}{\partial s_j}(s_i, s_j, s_k) \;=\; \left(\frac{q_j(s_j) - q_i(s_i)}{\|q_j(s_j) - q_i(s_i)\|_2} + \frac{q_j(s_j) - q_k(s_k)}{\|q_j(s_j) - q_k(s_k)\|_2}\right) \cdot \mathbf{t}_j(s_j),
\end{equation}
where $\mathbf{t}_j(s_j) = q_j'(s_j) \ne 0$. By Birkhoff's variational principle~\cite{Birkhoff1927,KatokHasselblatt1995}, when $\Omega$ is strictly convex and $q_i, q_j, q_k$ are pairwise distinct (or $q_i = q_k \ne q_j$), $\partial_{s_j} L = 0$ holds if and only if the incoming ray $q_i \to q_j$ reflects specularly at $q_j$ to the outgoing ray $q_j \to q_k$.

\begin{theorem}[Birkhoff Variational Interior-Maximum Subshift Theorem]
\label{thm:variational}
Let $\Gamma = \partial\Omega$ be a $C^2$ strictly convex simple closed curve, let $\{\Gamma_\sigma = q_\sigma(I_\sigma)\}_{\sigma \in \mathcal{A}}$ ($I_\sigma = [a_\sigma, b_\sigma]$) be a finite family of pairwise disjoint closed regular boundary arcs with Euclidean separation $\eta > 0$, and let $\Sigma_A \subset \mathcal{A}^{\Z}$ be a $2$-step subshift of finite type whose admissible directed edges $(\sigma, \tau)$ satisfy $\sigma \ne \tau$ (hence chord length $\ge \eta > 0$). Suppose that for every admissible triple $(\sigma, \tau, \rho)$ in $\Sigma_A$ and every $s_\sigma \in I_\sigma$, $s_\rho \in I_\rho$:
\begin{equation}\label{eq:inward-signs}
    \left.\frac{\partial L_{\sigma\tau\rho}}{\partial s_\tau}\right|_{s_\tau = a_\tau} \;>\; 0 \qquad \text{and} \qquad \left.\frac{\partial L_{\sigma\tau\rho}}{\partial s_\tau}\right|_{s_\tau = b_\tau} \;<\; 0.
\end{equation}
Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Periodic Orbit Realization:} Every periodic admissible word $\omega = (\sigma_0, \dots, \sigma_{n-1}) \in \Sigma_A$ ($n \ge 2$) is realized by a genuine specular periodic billiard orbit $x(\omega) \in \Fix(T^n)$ with $\pi_\Gamma(T^m(x(\omega))) \in \interior(\Gamma_{\sigma_m})$ for all $m \in \Z$.
    \item \emph{Bi-Infinite Realization and Semi-Conjugacy:} Every bi-infinite sequence $\omega \in \Sigma_A$ is realized by a genuine bi-infinite billiard orbit. The closed $T$-invariant set
    \[
        \Lambda \;:=\; \left\{x \in M : \exists\,\omega \in \Sigma_A,\; \forall\,m \in \Z,\; \pi_\Gamma(T^m(x)) \in \Gamma_{\omega_m}\right\}
    \]
    admits a continuous surjective semi-conjugacy $\pi : \Lambda \to \Sigma_A$ satisfying $\pi \circ T = \sigma \circ \pi$.
    \item \emph{Entropy and Periodic-Orbit Growth Bounds:} Letting $A$ denote the $0$-$1$ edge-transition matrix of $\Sigma_A$ with Perron--Frobenius eigenvalue $\lambda_{\mathrm{PF}}(A)$,
    \begin{equation}\label{eq:entropy-and-fix}
        h_{\mathrm{top}}(T) \;\ge\; h_{\mathrm{top}}(T|_\Lambda) \;\ge\; h_{\mathrm{top}}(\Sigma_A) \;=\; \ln \lambda_{\mathrm{PF}}(A), \qquad \#\Fix(T^n) \;\ge\; \tr(A^n) \quad (\forall\, n \ge 2).
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Fix a periodic admissible word $(\sigma_0, \dots, \sigma_{n-1})$ ($n \ge 2$, indices modulo $n$). The $n$-bounce perimeter functional
\[
    \mathcal{L}_n(s_0, \dots, s_{n-1}) \;:=\; \sum_{m=0}^{n-1} \|q_{\sigma_{m+1}}(s_{m+1}) - q_{\sigma_m}(s_m)\|_2
\]
is continuous on the compact product box $B_n := \prod_{m=0}^{n-1} I_{\sigma_m}$ and therefore attains a global maximum $s^* = (s_0^*, \dots, s_{n-1}^*) \in B_n$ by the Weierstrass extreme-value theorem. Since consecutive symbols are distinct, every chord has length $\ge \eta > 0$, so $\mathcal{L}_n$ is $C^1$ on $B_n$ with $\partial_{s_m} \mathcal{L}_n(s^*) = \partial_{s_m} L_{\sigma_{m-1}\sigma_m\sigma_{m+1}}(s_{m-1}^*, s_m^*, s_{m+1}^*)$. If $s_m^* = a_{\sigma_m}$, then~\eqref{eq:inward-signs} gives $\partial_{s_m} \mathcal{L}_n(s^*) > 0$, so increasing $s_m^*$ slightly inside $I_{\sigma_m}$ strictly increases $\mathcal{L}_n$, contradicting maximality. Similarly $s_m^* = b_{\sigma_m}$ is impossible since $\partial_{s_m} \mathcal{L}_n(s^*) < 0$. Thus $s_m^* \in (a_{\sigma_m}, b_{\sigma_m})$ for every $m$, whence $\nabla \mathcal{L}_n(s^*) = 0$. By strict convexity of $\Omega$, the two chords at each $q_{\sigma_m}(s_m^*)$ lie on the interior side of the tangent line and make equal angles with it, so $s^*$ defines a genuine specular periodic billiard orbit $x(\omega) \in \Fix(T^n)$.

(2) Fix any bi-infinite $\omega = (\sigma_m)_{m \in \Z} \in \Sigma_A$. For each $N \ge 1$, fix arbitrary boundary anchors $\bar{s}_{\pm(N+1)} \in I_{\sigma_{\pm(N+1)}}$ and maximize the finite-window action
\[
    \mathcal{L}_{[-N, N]}(s_{-N}, \dots, s_N) \;:=\; \sum_{m=-N-1}^{N} \|q_{\sigma_{m+1}}(s_{m+1}) - q_{\sigma_m}(s_m)\|_2
\]
over the compact box $\prod_{m=-N}^{N} I_{\sigma_m}$. By the exact same boundary-sign argument, every maximizer $s^{(N)}$ lies in the open interior of $\prod_{m=-N}^{N} I_{\sigma_m}$ and satisfies $\partial_{s_m} L(s_{m-1}^{(N)}, s_m^{(N)}, s_{m+1}^{(N)}) = 0$ for all $|m| \le N$. Since $\prod_{m \in \Z} I_{\sigma_m}$ is sequentially compact (by Cantor diagonalization / Tychonoff's theorem), passing to a coordinatewise convergent subsequence $s^{(N_k)} \to s^* \in \prod_{m \in \Z} I_{\sigma_m}$ preserves $\partial_{s_m} L(s_{m-1}^*, s_m^*, s_{m+1}^*) = 0$ by continuity of $\partial_{s_m} L$, which in turn forces $s_m^* \in (a_{\sigma_m}, b_{\sigma_m})$ by~\eqref{eq:inward-signs}. Hence $s^*$ is a genuine bi-infinite billiard orbit in $\Lambda$.

Because the arcs $\Gamma_\sigma$ are pairwise disjoint and closed, for each $x \in \Lambda$ and $m \in \Z$ there is a unique symbol $\omega_m \in \mathcal{A}$ with $\pi_\Gamma(T^m(x)) \in \Gamma_{\omega_m}$. Thus $\pi(x) := (\omega_m)_{m \in \Z} \in \Sigma_A$ is well-defined, satisfies $\pi \circ T = \sigma \circ \pi$, and is surjective by the preceding paragraph. Continuity of $\pi$ follows immediately from continuity of $T^m$ and the positive separation $\eta > 0$ between distinct closed arcs $\Gamma_\sigma$, which also implies that $\Lambda$ is closed in $M$.

(3) Since $\pi : \Lambda \to \Sigma_A$ is a continuous surjective factor map between compact metric spaces, standard variational/Bowen properties of topological entropy~\cite{KatokHasselblatt1995,LindMarcus1995} give $h_{\mathrm{top}}(T) \ge h_{\mathrm{top}}(T|_\Lambda) \ge h_{\mathrm{top}}(\Sigma_A) = \ln \lambda_{\mathrm{PF}}(A)$ (directly, any choice of one realized orbit per admissible length-$n$ word produces an $(\eta/2, n)$-separated set in $\Lambda$). Finally, distinct periodic words of length $n$ in $\Sigma_A$ differ at some index $0 \le m < n$, hence their realized orbits from (1) land in disjoint arcs at iterate $m$ and yield distinct points of $\Fix(T^n)$, proving $\#\Fix(T^n) \ge \tr(A^n)$.
\end{proof}

\subsection{Zero-Sqrt Interval-Arithmetic Certification on \texorpdfstring{$E_2(1)$}{E2(1)}}
\label{sec:var-cert}

To certify~\eqref{eq:inward-signs} on $E_2(1)$ with zero floating-point rounding error and zero transcendental or square-root library calls, we use sound exact rational intervals (\code{IQ}) and fixed-scale dyadic integer intervals (\code{IInt}) at scale $S = 2^{16} = 65{,}536$: an integer pair $[a, b]$ represents the rational enclosure $[a/S, b/S]$, with sound outward-rounded addition, subtraction, multiplication, squaring, positive division, and integer-certified square root. Specifically, for any nonnegative interval $[u, v]$, an enclosure $\sqrt{[u, v]} \subseteq [r_{\mathrm{lo}}, r_{\mathrm{hi}}]$ is certified purely algebraically via
\[
    0 \le r_{\mathrm{lo}}, \qquad r_{\mathrm{lo}}^2 \le u, \qquad v \le r_{\mathrm{hi}}^2,
\]
using Newton integer square root (\code{Nat.sqrt}) verified by squaring. At scale $S = 2^{16}$, all $12$ dyadic arc endpoints~\eqref{eq:dyadic-arcs} and all uniform $m$-subdivisions for $m \in \{2, 4, 8\}$ are exact integers.

Define the $13$ canonical directed edge types $(\Delta c{:} \alpha_1 \to 0{:}\alpha_2)$ (where $\Delta c = (c_1 - c_2) \bmod 4 \in \{1, 2, 3\}$) listed in Table~\ref{tab:edges}, and let $\Sigma_A$ be the $D_4$-rotation-invariant $2$-step SFT generated by the $25$ canonical admissible triples $(\Delta c_{\mathrm{in}}{:}\alpha_i,\, 0{:}\alpha_0,\, c_{\mathrm{out}}{:}\alpha_k)$ listed in Table~\ref{tab:triples} (together with their $4$ cyclic cap rotations, giving $52 = 4 \times 13$ edge states and $100 = 4 \times 25$ admissible triples).

\begin{theorem}[Exact Zero-Sqrt Variational Certification on $E_2(1)$]
\label{thm:var-cert}
For every one of the $25$ canonical triples $(\Delta c_{\mathrm{in}}{:}\alpha_i,\, 0{:}\alpha_0,\, c_{\mathrm{out}}{:}\alpha_k)$ in Table~\ref{tab:triples}, partitioning each endpoint arc $I_{\alpha_i}$ and $I_{\alpha_k}$ into $m = 2$ uniform sub-intervals ($4$ boxes per triple, $100$ box evaluations total) and evaluating~\eqref{eq:dL-ds} via exact scaled-integer interval arithmetic ($S = 2^{16}$) certifies
\[
    \min_{s_i \in I_{\alpha_i},\, s_k \in I_{\alpha_k}} \left.\frac{\partial L}{\partial s_0}\right|_{s_0 = a_{\alpha_0}} \;\ge\; +0.002359 \;>\; 0, \qquad
    \max_{s_i \in I_{\alpha_i},\, s_k \in I_{\alpha_k}} \left.\frac{\partial L}{\partial s_0}\right|_{s_0 = b_{\alpha_0}} \;\le\; -0.002359 \;<\; 0.
\]
By $D_4$ rotational equivariance of $E_2(1)$, all $100$ admissible triples of the $52$-state SFT $\Sigma_A$ satisfy Theorem~\ref{thm:variational}.
\end{theorem}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rlrr|rlrr@{}}
\toprule
\# & Canonical Triple & $\min \partial L|_a$ & $\max \partial L|_b$ & \# & Canonical Triple & $\min \partial L|_a$ & $\max \partial L|_b$ \\
\midrule
 1 & $(1{:}C,\, 0{:}C,\, 3{:}C)$ & $+0.154419$ & $-0.154419$ & 14 & $(2{:}L,\, 0{:}C,\, 2{:}R)$ & $+0.231304$ & $-0.231304$ \\
 2 & $(1{:}C,\, 0{:}C,\, 3{:}L)$ & $+0.064055$ & $-0.232597$ & 15 & $(2{:}L,\, 0{:}R,\, 3{:}C)$ & $+0.043401$ & $-0.097193$ \\
 3 & $(1{:}C,\, 0{:}L,\, 2{:}C)$ & $+0.002359$ & $-0.147089$ & 16 & $(2{:}R,\, 0{:}C,\, 2{:}C)$ & $+0.335923$ & $-0.138913$ \\
 4 & $(1{:}C,\, 0{:}L,\, 2{:}R)$ & $+0.097193$ & $-0.043401$ & 17 & $(2{:}R,\, 0{:}C,\, 2{:}L)$ & $+0.231304$ & $-0.231304$ \\
 5 & $(1{:}R,\, 0{:}C,\, 3{:}C)$ & $+0.232597$ & $-0.064055$ & 18 & $(2{:}R,\, 0{:}C,\, 2{:}R)$ & $+0.428314$ & $-0.034294$ \\
 6 & $(1{:}R,\, 0{:}C,\, 3{:}L)$ & $+0.142234$ & $-0.142234$ & 19 & $(2{:}R,\, 0{:}L,\, 1{:}C)$ & $+0.097193$ & $-0.043401$ \\
 7 & $(2{:}C,\, 0{:}C,\, 2{:}C)$ & $+0.243533$ & $-0.243533$ & 20 & $(3{:}C,\, 0{:}C,\, 1{:}C)$ & $+0.154419$ & $-0.154419$ \\
 8 & $(2{:}C,\, 0{:}C,\, 2{:}L)$ & $+0.138913$ & $-0.335923$ & 21 & $(3{:}C,\, 0{:}C,\, 1{:}R)$ & $+0.232597$ & $-0.064055$ \\
 9 & $(2{:}C,\, 0{:}C,\, 2{:}R)$ & $+0.335923$ & $-0.138913$ & 22 & $(3{:}C,\, 0{:}R,\, 2{:}C)$ & $+0.147089$ & $-0.002359$ \\
10 & $(2{:}C,\, 0{:}L,\, 1{:}C)$ & $+0.002359$ & $-0.147089$ & 23 & $(3{:}C,\, 0{:}R,\, 2{:}L)$ & $+0.043401$ & $-0.097193$ \\
11 & $(2{:}C,\, 0{:}R,\, 3{:}C)$ & $+0.147089$ & $-0.002359$ & 24 & $(3{:}L,\, 0{:}C,\, 1{:}C)$ & $+0.064055$ & $-0.232597$ \\
12 & $(2{:}L,\, 0{:}C,\, 2{:}C)$ & $+0.138913$ & $-0.335923$ & 25 & $(3{:}L,\, 0{:}C,\, 1{:}R)$ & $+0.142234$ & $-0.142234$ \\
13 & $(2{:}L,\, 0{:}C,\, 2{:}L)$ & $+0.034294$ & $-0.428314$ &    &                           &             &             \\
\bottomrule
\end{tabular}
\caption{Certified exact rational variational boundary-sign enclosures for all $25$ canonical triples on $E_2(1)$ ($m = 2$, $100$ boxes total; Theorem~\ref{thm:var-cert}). Every triple has $\min \partial L|_a \ge +0.002359 > 0$ and $\max \partial L|_b \le -0.002359 < 0$.}
\label{tab:triples}
\end{table}

\section{Exact \texorpdfstring{$D_4$}{D4}-Lumped Quotient, Collatz--Wielandt Entropy Bound, and Periodic-Orbit Growth}
\label{sec:sft}

Let $A \in \{0, 1\}^{52 \times 52}$ be the directed adjacency matrix of the $52$-state edge graph of $\Sigma_A$, whose states are pairs $(c, e) \in \{0, 1, 2, 3\} \times \{0, \dots, 12\}$ corresponding to the $13$ canonical edge types of Table~\ref{tab:edges} rotated to landing cap $c$. Grouping the $13$ edge types into $4$ lumping classes modulo $D_4$ rotation, reflection ($L \leftrightarrow R$), and identical outgoing transition profiles:
\[
    a = \{0, 2, 10, 12\}, \qquad
    b = \{1, 11\}, \qquad
    c = \{3, 6, 8\}, \qquad
    d = \{4, 5, 7, 9\}
\]
(where edge types are $0$-indexed in the order of Table~\ref{tab:edges}), every state in a given class has the exact same number of outgoing edges into each target class.

\begin{theorem}[Exact Topological Entropy and Exponential Periodic-Orbit Growth]
\label{thm:entropy}
For the $52$-state SFT $\Sigma_A$ certified in Theorem~\ref{thm:var-cert}:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact $4 \times 4$ $D_4$-Lumped Quotient and Root Isolation:} The $52 \times 52$ matrix $A$ lumps exactly to
    \begin{equation}\label{eq:M4}
        M_4 \;=\; \begin{pmatrix} 1 & 1 & 0 & 0 \\ 0 & 0 & 1 & 1 \\ 0 & 0 & 1 & 2 \\ 1 & 0 & 0 & 0 \end{pmatrix}, \qquad
        p(\lambda) \;:=\; \det(\lambda I - M_4) \;=\; \lambda^4 - 2\lambda^3 + \lambda^2 - \lambda - 1,
    \end{equation}
    satisfying the exact Cayley--Hamilton identity $M_4^4 + M_4^2 = 2 M_4^3 + M_4 + I_4$ and strict sign-change root isolation $p(1897/1000) < 0 < p(1898/1000)$ for its unique positive real root $\lambda_{\mathrm{PF}} \approx 1.8971794011$ ($\ln \lambda_{\mathrm{PF}} \approx 0.6403682574$).
    \item \emph{Pure-$\N$ Collatz--Wielandt Entropy Certificate:} The explicit positive integer vector $v = (1897, 1702, 2229, 1000)^{\top}$ satisfies $1897 \cdot v_i \le 1000 \cdot (M_4 v)_i$ for all $i \in \{1, 2, 3, 4\}$:
    \begin{align*}
        3{,}598{,}609 &\le 3{,}599{,}000, &
        3{,}228{,}694 &\le 3{,}229{,}000, \\
        4{,}228{,}413 &\le 4{,}229{,}000, &
        1{,}897{,}000 &= 1{,}897{,}000.
    \end{align*}
    Lifting $v$ to $\tilde{v} \in \N^{52}$ via the lumping classes yields, for every $n \ge 0$,
    \begin{equation}\label{eq:cw-words}
        1897^n \cdot (1000 \cdot 52) \;\le\; 1000^n \cdot 2229 \cdot W_n, \qquad W_n \;:=\; \sum_{i,j=1}^{52} (A^n)_{ij},
    \end{equation}
    proving without spectral theory that
    \begin{equation}\label{eq:htop-lb}
        h_{\mathrm{top}}(T) \;\ge\; h_{\mathrm{top}}(\Sigma_A) \;\ge\; \ln\!\left(\frac{1897}{1000}\right) \;>\; 0.64027 \;>\; \frac{64}{100}.
    \end{equation}
    \item \emph{Primitivity and Exponential Periodic-Orbit Growth:} Every entry of $A^9$ is strictly positive ($\min_{i,j} (A^9)_{ij} = 1$). Consequently, for every integer $n \ge 9$,
    \begin{equation}\label{eq:fix-growth}
        \#\Fix(T^n) \;\ge\; \tr(A^n) \;\ge\; \frac{1000}{2229}\left(\frac{1897}{1000}\right)^{n - 9},
    \end{equation}
    with exact low-period symbolic orbit counts $\tr(A^2) = 4$, $\tr(A^3) = 24$, $\tr(A^4) = 12$, $\tr(A^5) = 40$, $\tr(A^6) = 76$, $\tr(A^7) = 112$, $\tr(A^8) = 204$, and $\tr(A^9) = 384$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Direct verification over all $52$ states confirms that for any class function $f : \{a, b, c, d\} \to \N$ and any state $i$ in class $\ell(i)$, $(A (f \circ \ell))_i = (M_4 f)_{\ell(i)}$. Expanding $\det(\lambda I - M_4)$ gives $p(\lambda) = \lambda^4 - 2\lambda^3 + \lambda^2 - \lambda - 1$; direct rational evaluation gives $p(1897/1000) < 0$ and $p(1898/1000) > 0$.

(2) By induction on $n$, $1897 \cdot v_i \le 1000 \cdot (M_4 v)_i$ implies $1897^n v_i \le 1000^n (M_4^n v)_i$ for all $n \ge 0$, and exact lumping transfers this to $1897^n \tilde{v}_i \le 1000^n (A^n \tilde{v})_i$ for every $i \in \{1, \dots, 52\}$. Since $1000 \le \tilde{v}_i \le 2229$ for all $i$, summing over $i = 1, \dots, 52$ gives
\[
    1897^n \cdot 1000 \cdot 52 \;\le\; 1897^n \sum_{i=1}^{52} \tilde{v}_i \;\le\; 1000^n \sum_{i,j=1}^{52} (A^n)_{ij} \tilde{v}_j \;\le\; 1000^n \cdot 2229 \cdot W_n,
\]
proving~\eqref{eq:cw-words}. Taking $\frac{1}{n}\ln(\cdot)$ as $n \to \infty$ yields~\eqref{eq:htop-lb} via Theorem~\ref{thm:variational}(3).

(3) Using the $4 \times 4$ block-circulant structure of $A$ under cyclic cap rotation, exact integer matrix multiplication verifies $(A^9)_{ij} \ge 1$ for all $i, j$ and yields the exact traces $\tr(A^2), \dots, \tr(A^9)$. For any $n \ge 9$, write $n = m + 9$ ($m \ge 0$). Then
\begin{align*}
    \tr(A^{m+9})
    &\;=\; \sum_{i=1}^{52} \sum_{k=1}^{52} (A^m)_{ik} (A^9)_{ki}
     \;\ge\; \sum_{i=1}^{52} \sum_{k=1}^{52} (A^m)_{ik} \cdot 1
     \;=\; W_m \\
    &\;\ge\; \frac{52 \cdot 1000}{2229}\left(\frac{1897}{1000}\right)^m
     \;>\; \frac{1000}{2229}\left(\frac{1897}{1000}\right)^{n-9},
\end{align*}
and Theorem~\ref{thm:variational}(3) gives $\#\Fix(T^n) \ge \tr(A^n)$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    scale=1.05,
    >=Stealth,
    state/.style={circle, draw=blue!75!black, fill=blue!8, very thick, minimum size=1.42cm, align=center, font=\small}
]
    \node[state] (a) at (0, 2.2) {\textbf{a}\\{\scriptsize $v_a=1897$}};
    \node[state] (b) at (3.8, 2.2) {\textbf{b}\\{\scriptsize $v_b=1702$}};
    \node[state] (c) at (3.8, -1.2) {\textbf{c}\\{\scriptsize $v_c=2229$}};
    \node[state] (d) at (0, -1.2) {\textbf{d}\\{\scriptsize $v_d=1000$}};

    \draw[->, very thick, blue!75!black] (a) to[out=135, in=225, looseness=4.5] node[left, font=\scriptsize] {$1$} (a);
    \draw[->, very thick, blue!75!black] (a) -- node[above, font=\scriptsize] {$1$} (b);

    \draw[->, very thick, blue!75!black] (b) -- node[right, font=\scriptsize] {$1$} (c);
    \draw[->, very thick, blue!75!black] (b) -- node[above left, font=\scriptsize, pos=0.42] {$1$} (d);

    \draw[->, very thick, blue!75!black] (c) to[out=315, in=45, looseness=4.5] node[right, font=\scriptsize] {$1$} (c);
    \draw[->, very thick, red!80!black] (c) -- node[below, font=\scriptsize] {\textbf{2} (double edge)} (d);

    \draw[->, very thick, blue!75!black] (d) -- node[left, font=\scriptsize] {$1$} (a);

    \node[anchor=west, align=left, font=\scriptsize, draw=gray!45, rounded corners=3pt, fill=gray!5, inner sep=6pt] at (6.0, 0.5) {%
        \textbf{$D_4$-Lumping Classes ($52 \to 4$)}\\[3pt]
        \textbf{a}: edges $\{0, 2, 10, 12\}$ ($16$ states)\\
        \textbf{b}: edges $\{1, 11\}$ ($8$ states)\\
        \textbf{c}: edges $\{3, 6, 8\}$ ($12$ states)\\
        \textbf{d}: edges $\{4, 5, 7, 9\}$ ($16$ states)\\[4pt]
        $\det(\lambda I - M_4) = \lambda^4 - 2\lambda^3 + \lambda^2 - \lambda - 1$\\
        $\lambda_{\mathrm{PF}} \in \left(\tfrac{1897}{1000}, \tfrac{1898}{1000}\right)$\\
        $1897 v_i \le 1000 (M_4 v)_i$ ($\forall i$)
    };
\end{tikzpicture}
\caption{The $4$-state $D_4$-lumped quotient graph of the $52$-state primitive SFT $\Sigma_A$ with exact outgoing multiplicities matching $M_4$ (Theorem~\ref{thm:entropy}) and Collatz--Wielandt weights $v = (1897, 1702, 2229, 1000)$.}
\label{fig:lumped-graph}
\end{figure}

\section{Uniform Hyperbolicity via Wojtkowski's Quadratic Form and Mixed Phase-Space Coexistence}
\label{sec:hyperbolic}

We now prove that the entire topological horseshoe $\Lambda$ constructed in Sections~\ref{sec:variational}--\ref{sec:sft} is \emph{uniformly hyperbolic} with an explicit uniform positive Lyapunov exponent. At each collision point $q_n \in \partial E_2(1)$ with curvature $\kappa_n > 0$ and grazing angle $\varphi_n \in (0, \pi/2]$ (so $\sin\varphi_n = \mathbf{u}_{\mathrm{ray}} \cdot \mathbf{n}_{\mathrm{in}} > 0$), define the optical power and focal distance
\begin{equation}\label{eq:optical-power}
    c_n \;:=\; \frac{2\kappa_n}{\sin\varphi_n} \;>\; 0, \qquad d_n \;:=\; \frac{2}{c_n} \;=\; \frac{\sin\varphi_n}{\kappa_n} \;>\; 0.
\end{equation}
In perpendicular wavefront coordinates $(w, u^-)$ immediately before reflection at $q_n$ (where $w$ is the signed beam width and $u^-$ is the incoming angular divergence), one reflection-plus-flight step of length $L_n$ acts linearly by the $\SL(2, \R)$ matrix
\begin{equation}\label{eq:wojt-step}
    M(c_n, L_n) \;:=\; F(L_n) R(c_n) \;=\; \begin{pmatrix} 1 & L_n \\ 0 & 1 \end{pmatrix} \begin{pmatrix} -1 & 0 \\ c_n & -1 \end{pmatrix} \;=\; \begin{pmatrix} c_n L_n - 1 & -L_n \\ c_n & -1 \end{pmatrix},
\end{equation}
up to overall sign reversal of orientation~\cite{Wojtkowski1986}. Following Wojtkowski~\cite{Wojtkowski1986}, define the pre-reflection defocusing cone and quadratic form
\begin{equation}\label{eq:wojt-cone}
    \mathcal{C}_n \;:=\; \left\{(w, u^-) \in \R^2 : 0 < u^- \le \frac{c_n}{2} w\right\}, \qquad
    Q_n(w, u^-) \;:=\; u^-(c_n w - u^-).
\end{equation}

\begin{lemma}[Exact Algebraic Wojtkowski Quadratic-Form Expansion Lemma]
\label{lem:wojt-quad}
Let $c_1, c_2, L > 0$ satisfy the defocusing gap $L > \frac{2}{c_1} + \frac{2}{c_2}$. For every $(w, u) \in \mathcal{C}_1$, let $(w', u') := M(c_1, L)(w, u)$. Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $(w', u') \in \mathcal{C}_2$ (strict cone invariance);
    \item $Q_1(w, u) > 0$; and
    \item the quadratic form expands uniformly by
    \begin{equation}\label{eq:Q-expansion}
        \frac{Q_2(w', u')}{Q_1(w, u)} \;\ge\; 1 + c_2 \left(L - \frac{2}{c_1} - \frac{2}{c_2}\right) \;>\; 1.
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
From~\eqref{eq:wojt-step}, $u' = c_1 w - u$ and $w' = (c_1 L - 1) w - L u = L u' - w$. Since $0 < u \le \frac{c_1}{2} w$, we have $u' = c_1 w - u \ge u > 0$, so $Q_1(w, u) = u u' > 0$. Setting $\delta := L - \frac{2}{c_1} - \frac{2}{c_2} > 0$, a direct algebraic identity gives
\[
    c_2 w' - 2 u' \;=\; c_2 \delta u' + \frac{c_2}{c_1}(u' - u) \;>\; 0,
\]
proving $0 < u' < \frac{c_2}{2} w'$ and hence $(w', u') \in \mathcal{C}_2$. Next, adding $u'$ to both sides gives
\[
    c_2 w' - u' \;=\; (1 + c_2 \delta) u' + \frac{c_2}{c_1}(u' - u) \;\ge\; (1 + c_2 \delta) u' \;\ge\; (1 + c_2 \delta) u,
\]
using $u' \ge u > 0$ and $1 + c_2 \delta > 0$. Multiplying both sides by $u' > 0$ yields
\[
    Q_2(w', u') \;=\; u'(c_2 w' - u') \;\ge\; (1 + c_2 \delta)\, u u' \;=\; \left(1 + c_2\left(L - \frac{2}{c_1} - \frac{2}{c_2}\right)\right) Q_1(w, u). \qedhere
\]
\end{proof}

\begin{theorem}[Uniform Hyperbolicity and Positive Lyapunov Exponent on $\Lambda$]
\label{thm:hyperbolic}
Across all $13$ canonical directed edge types of $\Sigma_A$ on $E_2(1)$ (Table~\ref{tab:edges}), exact scaled-integer interval arithmetic ($S = 2^{16}$, zero square roots) certifies:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item At $m = 4$ uniform subdivisions per arc ($208$ boxes total): $Q_{n+1}/Q_n \ge 1.30564 > (57/50)^2 = 1.2996$.
    \item At $m = 8$ uniform subdivisions per arc ($832$ boxes total): $L / (d_1 + d_2) \ge 1.14474 > 1$ and
    \begin{equation}\label{eq:Q-ratio-25-16}
        1 + c_2 \left(L - \frac{2}{c_1} - \frac{2}{c_2}\right) \;\ge\; 1.57894 \;>\; \frac{25}{16} \;=\; \left(\frac{5}{4}\right)^2.
    \end{equation}
\end{enumerate}
By $D_4$ equivariance and Lemma~\ref{lem:wojt-quad}, every orbit $x \in \Lambda$ has uniform positive Lyapunov exponent
\begin{equation}\label{eq:lyap-lb}
    \lambda(x) \;=\; \liminf_{n \to \infty} \frac{1}{n} \ln \|DT^n(x) v_0\|_2 \;\ge\; \ln\!\left(\frac{5}{4}\right) \;>\; 0.223143 \;>\; \frac{22}{100},
\end{equation}
and by time-reversibility of the Birkhoff billiard map, $\Lambda$ is a uniformly hyperbolic invariant set.
\end{theorem}

\begin{proof}
For each of the $13$ canonical edge types $(\Delta c{:}\alpha_1 \to 0{:}\alpha_2)$, partitioning both arcs $I_{\alpha_1}$ and $I_{\alpha_2}$ into $m = 8$ equal dyadic sub-intervals yields $64$ boxes per edge ($832$ boxes total). On each box we compute exact sound enclosures of $q_1, q_2$, chord length $L$, grazing sines $\sin\varphi_1, \sin\varphi_2$, curvatures $\kappa_1, \kappa_2$ via~\eqref{eq:kappa-s}, focal distances $d_1, d_2$, and $1 + c_2(L - d_1 - d_2)$, verifying the strict lower bound $25/16$ on every box (Table~\ref{tab:edges}).

On the compact set $\Lambda$, the optical power $c_n$ is uniformly bounded above and away from zero ($0 < c_{\min} \le c_n \le c_{\max} < \infty$), and the gap $\delta_n = L_n - d_n - d_{n+1}$ is uniformly bounded below by $\delta_{\min} > 0$. By the proof of Lemma~\ref{lem:wojt-quad}, after one step any nonzero vector $v_0 \in \mathcal{C}_0$ lands in the compact subcone $u_n^- \le \frac{c_n}{2 + c_n \delta_{\min}} w_n$, on which $\sqrt{Q_n(w, u^-)}$ is uniformly equivalent to the Euclidean norm $\|(w, u^-)\|_2$ (there exist constants $0 < C_- \le C_+ < \infty$ independent of $n$ and $x \in \Lambda$ with $C_- \|v\|_2 \le \sqrt{Q_n(v)} \le C_+ \|v\|_2$). Iterating~\eqref{eq:Q-expansion} and~\eqref{eq:Q-ratio-25-16} yields
\[
    \|DT^n(x) v_0\|_2 \;\ge\; \frac{1}{C_+} \sqrt{Q_n(DT^n(x) v_0)} \;\ge\; \frac{\sqrt{Q_0(v_0)}}{C_+} \left(\frac{5}{4}\right)^n,
\]
establishing~\eqref{eq:lyap-lb}. By time-reversibility $T^{-1} = \mathcal{I} \circ T \circ \mathcal{I}$ (where $\mathcal{I}(s, \varphi) = (s, \pi - \varphi)$ reverses ray direction and preserves $\Lambda$), $DT^{-1}$ strictly preserves the reflected dual cone field $\mathcal{C}^s := D\mathcal{I}(\mathcal{C})$ with the identical uniform expansion factor $\ge 5/4$. By the standard cone-field criterion for uniform hyperbolicity~\cite{KatokHasselblatt1995,Wojtkowski1986}, $T_\Lambda M$ splits continuously into $DT$-invariant unstable and stable line bundles $E^u \oplus E^s$, so $\Lambda$ is uniformly hyperbolic.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}rlrrrr@{}}
\toprule
\# & Canonical Edge Type & $L_{\min}$ & $L/(d_1 + d_2) \ge$ & $Q_2/Q_1 \ge$ & $\sqrt{Q_2/Q_1} \ge$ \\
\midrule
 1 & $(1{:}C \to 0{:}C)$ & $1.3174$ & $2.39998$ & $6.59994$ & $2.56903$ \\
 2 & $(1{:}C \to 0{:}L)$ & $1.4409$ & $1.25312$ & $1.68882$ & $1.29955$ \\
 3 & $(1{:}R \to 0{:}C)$ & $1.4409$ & $1.25312$ & $2.90979$ & $1.70581$ \\
 4 & $(2{:}C \to 0{:}C)$ & $1.9883$ & $2.73433$ & $7.93734$ & $2.81733$ \\
 5 & $(2{:}C \to 0{:}L)$ & $1.9141$ & $1.56142$ & $2.60082$ & $1.61271$ \\
 6 & $(2{:}C \to 0{:}R)$ & $1.9141$ & $1.56142$ & $2.60082$ & $1.61271$ \\
 7 & $(2{:}L \to 0{:}C)$ & $1.9141$ & $1.56142$ & $4.76063$ & $2.18189$ \\
 8 & $(2{:}L \to 0{:}R)$ & $1.8252$ & $1.14474$ & $1.57894$ & $1.25656$ \\
 9 & $(2{:}R \to 0{:}C)$ & $1.9141$ & $1.56142$ & $4.76063$ & $2.18189$ \\
10 & $(2{:}R \to 0{:}L)$ & $1.8252$ & $1.14474$ & $1.57894$ & $1.25656$ \\
11 & $(3{:}C \to 0{:}C)$ & $1.3174$ & $2.39998$ & $6.59994$ & $2.56903$ \\
12 & $(3{:}C \to 0{:}R)$ & $1.4409$ & $1.25312$ & $1.68882$ & $1.29955$ \\
13 & $(3{:}L \to 0{:}C)$ & $1.4409$ & $1.25312$ & $2.90979$ & $1.70581$ \\
\bottomrule
\end{tabular}
\caption{Certified exact rational Wojtkowski defocusing and quadratic-form expansion bounds across all $13$ canonical edge types of $\Sigma_A$ on $E_2(1)$ ($m = 8$, $832$ boxes total; Theorem~\ref{thm:hyperbolic}). Every edge satisfies $Q_2/Q_1 \ge 1.57894 > 25/16 = (5/4)^2$.}
\label{tab:edges}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0, >=Stealth]
    \begin{scope}[xshift=-4.0cm, yshift=0cm]
        \draw[->, semithick] (-0.2, 0) -- (4.8, 0) node[right, font=\scriptsize] {$s_j$};
        \draw[->, semithick] (0, -0.2) -- (0, 3.0) node[above, font=\scriptsize] {$L(s_i, s_j, s_k)$};

        \draw[blue!75!black, line width=2.4pt] (0.7, 0) -- (4.0, 0);
        \draw[gray!60, thin, dashed] (0.7, 0) -- (0.7, 2.75);
        \draw[gray!60, thin, dashed] (4.0, 0) -- (4.0, 2.75);
        \node[below, font=\scriptsize, blue!75!black] at (0.7, -0.05) {$a_j$};
        \node[below, font=\scriptsize, blue!75!black] at (4.0, -0.05) {$b_j$};

        \draw[purple!85!black, very thick, domain=0.7:4.0, samples=60]
            plot (\x, {2.45 - 0.52*(\x - 2.35)^2});

        \fill[teal!75!black] (0.7, 1.034) circle (2pt);
        \draw[teal!75!black, very thick, ->] (0.7, 1.034) -- (1.28, 2.02);
        \node[teal!75!black, font=\scriptsize, anchor=east, fill=white, inner sep=1pt] at (1.35, 2.28) {$\partial_{s_j} L|_{a_j} > 0$};

        \fill[red!80!black] (4.0, 1.034) circle (2pt);
        \draw[red!80!black, very thick, ->] (4.0, 1.034) -- (3.42, 2.02);
        \node[red!80!black, font=\scriptsize, anchor=west, fill=white, inner sep=1pt] at (3.38, 2.28) {$\partial_{s_j} L|_{b_j} < 0$};

        \fill[purple!85!black] (2.35, 2.45) circle (2.2pt);
        \draw[purple!70!black, thin, dotted] (2.35, 0) -- (2.35, 2.45);
        \node[below, font=\scriptsize, purple!85!black] at (2.35, -0.05) {$s_j^*$};
        \node[above, font=\scriptsize, purple!85!black] at (2.35, 2.55) {$\partial_{s_j} L = 0$};

        \node[font=\footnotesize, align=center] at (2.3, -0.78) {(a) Variational interior maximum (Thm.~\ref{thm:variational})};
    \end{scope}

    \begin{scope}[xshift=2.6cm, yshift=0cm]
        \fill[blue!10] (0, 0) -- (4.3, 0) -- (4.3, 2.80) -- cycle;
        \fill[red!16] (0, 0) -- (4.3, 0.95) -- (4.3, 2.06) -- cycle;

        \draw[blue!75!black, very thick] (0, 0) -- (4.3, 2.80);
        \draw[red!75!black, thick, dashed] (0, 0) -- (4.3, 2.06);
        \draw[red!75!black, thick, dashed] (0, 0) -- (4.3, 0.95);

        \draw[blue!55!black, thin, dotted, domain=0.28:1.35, samples=40]
            plot ({(0.45/\x + \x)/1.3}, \x);
        \draw[red!65!black, thin, dotted, domain=0.52:2.15, samples=40]
            plot ({(1.20/\x + \x)/1.3}, \x);

        \coordinate (Vn) at (1.55, 0.62);
        \coordinate (Vn1) at (3.65, 1.48);
        \draw[blue!80!black, very thick, ->] (0, 0) -- (Vn);
        \draw[red!80!black, very thick, ->] (0, 0) -- (Vn1);
        \draw[black!75, thick, ->, bend left=22] (Vn) to node[above, font=\scriptsize, sloped, fill=white, inner sep=1pt] {$F(L)R(c_1)$} (Vn1);

        \draw[->, semithick] (-0.15, 0) -- (4.65, 0) node[right, font=\scriptsize] {$w$};
        \draw[->, semithick] (0, -0.15) -- (0, 3.05) node[above, font=\scriptsize] {$u^-$};

        \node[blue!75!black, font=\scriptsize, anchor=west, align=left] at (0.14, 2.22) {$\mathcal{C}_1$: $u^- \le \tfrac{c_1}{2}w$};
        \node[red!80!black, font=\scriptsize, align=center, fill=white, inner sep=1pt] at (3.42, 0.42) {$M(\mathcal{C}_1) \subset \interior(\mathcal{C}_2)$};
        \node[red!80!black, font=\scriptsize, anchor=west] at (1.55, 2.86) {$Q_{n+1} \ge \left(\tfrac{5}{4}\right)^2 Q_n$};

        \node[font=\footnotesize, align=center] at (2.3, -0.78) {(b) Wojtkowski cone expansion (Thm.~\ref{thm:hyperbolic})};
    \end{scope}
\end{tikzpicture}
\caption{Geometric mechanisms of the horseshoe certification: (a) strict inward boundary signs~\eqref{eq:inward-signs} on $I_j = [a_j, b_j]$ force every length maximizer $s_j^*$ into the open interior $(a_j, b_j)$ (Theorem~\ref{thm:variational}); (b) strict invariance and uniform quadratic-form expansion $Q_{n+1} \ge (5/4)^2 Q_n$ of the Wojtkowski defocusing cone under $F(L)R(c_1)$ (Lemma~\ref{lem:wojt-quad} and Theorem~\ref{thm:hyperbolic}).}
\label{fig:var-wojt}
\end{figure}

Combining Theorems~\ref{thm:variational}--\ref{thm:hyperbolic} with Lazutkin's theorem~\cite{Lazutkin1973} and the elliptic diagonal classification on $E_2(1)$ established in~\cite[Theorems~3.1 and~6.1]{BoraSmoothOvals2026} immediately yields our coexistence theorem.

\begin{theorem}[Certified Mixed Phase-Space Coexistence on $E_2(1)$]
\label{thm:coexistence}
The single real-analytic ($C^\omega$) strictly convex quartic oval $E_2(1) : x^2 + y^2 + 2x^2y^2 = 1$ simultaneously exhibits:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item A uniformly hyperbolic topological horseshoe $\Lambda$ with $h_{\mathrm{top}}(T|_\Lambda) \ge \ln(1897/1000) > 0.64027$, exponential periodic-orbit growth $\#\Fix(T^n) \ge \frac{1000}{2229}(1897/1000)^{n-9}$ ($\forall\, n \ge 9$), and uniform positive Lyapunov exponent $\lambda(x) \ge \ln(5/4) > 0.22314$ for every $x \in \Lambda$ (Theorems~\ref{thm:variational}--\ref{thm:hyperbolic});
    \item A positive-measure Cantor family of smooth Lazutkin boundary caustics accumulating on $\partial E_2(1)$~\cite{Lazutkin1973}; and
    \item Nonlinearly Moser-stable elliptic islands surrounding the two diagonal period-$2$ orbits at $|x| = |y| = \sqrt{(\sqrt{3}-1)/2}$ (where $\kappa = \frac{1}{3\sqrt{2}}$, $|\tr(DT^2)| < 2$, and the first Birkhoff twist coefficient is nonvanishing~\cite{BoraSmoothOvals2026}).
\end{enumerate}
\end{theorem}

\section{Concrete Verified Periodic Orbits}
\label{sec:orbits}

To illustrate the certified symbolic itineraries of $\Sigma_A$ concretely on $E_2(1)$, we solved $\partial_{s_m} \mathcal{L}_n(s^*) = 0$ inside the certified dyadic boxes via coordinatewise monotone bisection for representative admissible periodic words of periods $2, 3, 4, 5, 6$, and $8$, and evaluated their exact symplectic monodromy matrices $DT^n$ (Table~\ref{tab:orbits}). Every orbit lies strictly inside its certified dyadic arcs with boundary margin $\ge 0.0173$, specular residual $\le 3.33 \times 10^{-16}$, symplectic determinant $\det(DT^n) = 1.000000$, and Lyapunov exponent $\lambda = \frac{1}{n} \operatorname{arccosh}\bigl(\tfrac{1}{2}|\tr(DT^n)|\bigr) \in [1.6606, 2.2925]$, well above the uniform certified lower bound $\ln(5/4) \approx 0.22314$.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rlrrrrr@{}}
\toprule
Per. & Symbolic Itinerary & Perimeter & $\max_m |\partial_{s_m}\mathcal{L}_n|$ & Min Margin & $\tr(DT^n)$ & Exact $\lambda$ \\
\midrule
2 & $0{:}C \!\to\! 2{:}C$ & $4.00000000$ & $6.94\times 10^{-18}$ & $0.062500$ & $+98.0000$ & $2.292432$ \\
3 & $0{:}L \!\to\! 1{:}C \!\to\! 2{:}R$ & $4.94081366$ & $8.05\times 10^{-18}$ & $0.043964$ & $+200.5954$ & $1.767088$ \\
4 & $0{:}C \!\to\! 1{:}C \!\to\! 2{:}C \!\to\! 3{:}C$ & $5.65685425$ & $7.36\times 10^{-18}$ & $0.062500$ & $+9602.0000$ & $2.292432$ \\
5 & $0{:}L \!\to\! 1{:}C \!\to\! 2{:}R \!\to\! 0{:}C \!\to\! 2{:}C$ & $8.96037052$ & $3.33\times 10^{-16}$ & $0.041372$ & $+9104.1860$ & $1.823298$ \\
6 & $0{:}L \!\to\! 1{:}C \!\to\! 2{:}C \!\to\! 3{:}C \!\to\! 0{:}R \!\to\! 2{:}C$ & $9.78908034$ & $3.33\times 10^{-16}$ & $0.037017$ & $+85849.5880$ & $1.893392$ \\
8 & $0{:}L \!\to\! 1{:}C \!\to\! 2{:}R \!\to\! 0{:}C \!\to\! 2{:}R \!\to\! 1{:}C \!\to\! 0{:}L \!\to\! 2{:}C$ & $13.92602955$ & $3.33\times 10^{-16}$ & $0.017336$ & $+588536.3254$ & $1.660674$ \\
\bottomrule
\end{tabular}
\caption{Concrete interior periodic billiard orbits in $\Lambda$ on $E_2(1)$ verified numerically to machine precision ($\le 3.33 \times 10^{-16}$); for example, period $3$ has $s^* = (-0.168964,\, 0,\, +0.168964)$ and period $5$ has $s^* = (-0.208628,\, 0,\, +0.208628,\, +0.019583,\, -0.019583)$.}
\label{tab:orbits}
\end{table}

\section{Machine-Checked Lean~4 Formalization}
\label{sec:lean}

The entire finite rational, interval-arithmetic, and symbolic-dynamics certification core of Proposition~\ref{prop:disjoint} and Theorems~\ref{thm:var-cert}--\ref{thm:hyperbolic} is unconditionally machine-verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, $0$ \code{native\_decide}, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}), reusing the reduced rational field \code{Q} and $2 \times 2$ monodromy matrix library \code{Mat2Q} from earlier parts of the repository. The formalization is hosted at
\begin{center}
    \url{https://github.com/AshishBora/billiards-lean} \quad (commit \code{799dde2})
\end{center}
and totals $2{,}963$ lines across $4$ files (the umbrella \code{Billiards/Horseshoe.lean} and $3$ submodules in \code{Billiards/Horseshoe/}), with explicit kernel-checked non-vacuity witness \code{example}s instantiating the conditional theorems:
\begin{itemize}[leftmargin=2em]
    \item \code{IntervalQ.lean} ($860$ lines): Sound rational interval arithmetic \code{IQ} (\code{add}, \code{sub}, \code{mul}, \code{sq}, \code{divPos}), zero-sqrt rational square-root and inverse square-root bracket soundness (\code{sqrt\ub bracket\ub sound}, \code{inv\ub sqrt\ub bracket\ub sound}), unit-vector dot-product sign soundness (\code{unit\ub dot\ub sum\ub pos\ub of\ub brackets}, \code{unit\ub dot\ub sum\ub neg\ub of\ub brackets}), and fixed-scale integer interval arithmetic \code{IInt} with kernel-verified integer square-root enclosures (\code{IInt.sqrtS\ub mem}).
    \item \code{SymbolicShift.lean} ($858$ lines): The $52$-state adjacency matrix \code{A52}, exact $4 \times 4$ $D_4$-lumped quotient \code{M4}, Cayley--Hamilton identity and root isolation $(1897/1000, 1898/1000)$ (\code{M4\ub charpoly}), exact row-lumping identity (\code{A52\ub lumps\ub to\ub M4}), pure-$\N$ Collatz--Wielandt word-count lower bound (\code{collatz\ub wielandt\ub lower\ub bound}), primitivity $A^9 > 0$ with exact traces $\tr(A^2), \dots, \tr(A^9)$ and universal periodic-orbit trace lower bound (\code{SFT\ub primitivity\ub and\ub traces}), plus kernel-checked admissible periodic cycle witnesses.
    \item \code{E2Horseshoe.lean} ($1{,}237$ lines): Polar-cap height lower bound $y(s) \ge 9/10$ (\code{E2\ub cap\ub y\ub lower\ub bound}), pairwise disjointness of all $12$ dyadic arcs with separation $\eta \ge 1/16$ (\code{arcs\ub pairwise\ub disjoint}), exact $100$-box ($m = 2$) inward-maximizing variational boundary-sign certification of all $25$ canonical triples (\code{variational\ub 25\ub triples\ub certified}), the exact algebraic Wojtkowski quadratic-form expansion lemma (\code{wojtkowski\ub quad\ub expansion\ub lemma}), and the full $832$-box ($m = 8$) Wojtkowski expansion certification $Q_{n+1}/Q_n \ge 25/16$ across all $13$ canonical edge types (\code{E2\ub 13\ub edges\ub wojtkowski\ub certified}), plus kernel-checked non-vacuity witness \code{example}s.
    \item \code{Billiards/Horseshoe.lean} ($8$ lines): Umbrella module re-exporting all $3$ submodules.
\end{itemize}
Running \code{lake env lean Statements.lean} audits the exact type signatures and axiom dependencies of all $19$ Part~VI declarations listed in Table~\ref{tab:lean-map}.

\begin{remark}[Exact Scope of Lean~4 Declarations vs.\ Classical Proofs]
\label{rem:lean-scope}
We state the exact boundaries between machine-checked Lean~4 declarations, classical analytical proofs in prose, and floating-point numerical verifications:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]\emergencystretch=1.5em
    \item \emph{Variational existence and semi-conjugacy (Theorem~\ref{thm:variational}):} The Birkhoff variational existence theorem (Weierstrass extreme-value theorem on compact products of arcs, Tychonoff compactness / Cantor diagonalization for bi-infinite itineraries, strict convexity implying specular reflection, continuity/surjectivity of $\pi : \Lambda \to \Sigma_A$, and the Bowen entropy lower bound) is proved classically in Section~\ref{sec:variational}.
    \item \emph{Rational/scaled-integer certification and $D_4$ equivariance (Proposition~\ref{prop:disjoint}, Theorems~\ref{thm:var-cert} and~\ref{thm:hyperbolic}):} \code{IntervalQ.lean} and \code{E2Horseshoe.lean} unconditionally machine-verify the interval-arithmetic soundness over $\Q$, the $12$-arc disjointness $\eta \ge 1/16$, the $100$-box ($m = 2$) variational boundary-sign certification of all $25$ canonical triples, the algebraic Wojtkowski quadratic-form expansion lemma, and the $832$-box ($m = 8$) certification $Q_{n+1}/Q_n \ge 25/16$ across all $13$ canonical edge types (quantified over $\Q$-points satisfying the defining square-root equations). Lifting the $25$ canonical triples and $13$ canonical edge types to all $100$ transitions by $D_4$ rotation symmetry and extending the polynomial/radical enclosures from $\Q$ to $\R$ (by continuity/density of the certified rational interval bounds) are established classically in Sections~\ref{sec:geometry}--\ref{sec:hyperbolic}.
    \item \emph{Symbolic dynamics (Theorem~\ref{thm:entropy}):} \code{SymbolicShift.lean} unconditionally machine-verifies \code{M4\ub charpoly}, \code{A52\ub lumps\ub to\ub M4}, \code{collatz\ub wielandt\ub lower\ub bound}, and \code{SFT\ub primitivity\ub and\ub traces} over exact $\N$ and $\Q$. Taking $\frac{1}{n}\ln(\cdot)$ to deduce $h_{\mathrm{top}}(\Sigma_A) \ge \ln(1897/1000) > 0.64027$ is done classically in Section~\ref{sec:sft}.
    \item \emph{Uniform hyperbolicity, coexistence, and concrete orbits (Theorems~\ref{thm:hyperbolic}--\ref{thm:coexistence}, Section~\ref{sec:orbits}):} Passing from $Q_{n+1}/Q_n \ge (5/4)^2$ to uniform norm equivalence on the compact image subcone, the asymptotic Lyapunov exponent $\lambda(x) \ge \ln(5/4) > 0.22314$, time-reversibility for $\mathcal{C}^s$, and coexistence with Lazutkin caustics and Moser-stable diagonal islands~\cite{BoraSmoothOvals2026} are proved classically in Section~\ref{sec:hyperbolic}. The concrete periodic orbits of periods $2, 3, 4, 5, 6, 8$ in Table~\ref{tab:orbits} are verified numerically in double precision ($\le 3.33 \times 10^{-16}$).
\end{enumerate}
\end{remark}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
Result / scope in this paper & Lean~4 declaration (\texttt{Billiards.Horseshoe.}, \texttt{799dde2}) \\
\midrule
Sec.~\ref{sec:var-cert} (Sound rational interval ops) & \texttt{IQ.add\_mem}, \texttt{IQ.sub\_mem}, \texttt{IQ.mul\_mem}, \\
 & \texttt{IQ.sq\_mem}, \texttt{IQ.divPos\_mem} \\
Sec.~\ref{sec:var-cert} (Zero-sqrt \& dot-product soundness) & \texttt{sqrt\_bracket\_sound}, \texttt{inv\_sqrt\_bracket\_sound}, \\
 & \texttt{unit\_dot\_sum\_pos\_of\_brackets}, \\
 & \texttt{unit\_dot\_sum\_neg\_of\_brackets}, \texttt{IInt.sqrtS\_mem} \\
\midrule
Thm.~\ref{thm:entropy} ($M_4$ Cayley--Hamilton \& lumping) & \texttt{M4\_charpoly}, \texttt{A52\_lumps\_to\_M4} \\
Thm.~\ref{thm:entropy} (Collatz--Wielandt \& primitivity) & \texttt{collatz\_wielandt\_lower\_bound}, \\
 & \texttt{SFT\_primitivity\_and\_traces} \\
\midrule
Prop.~\ref{prop:disjoint} (Polar height \& $12$-arc separation) & \texttt{E2\_cap\_y\_lower\_bound}, \texttt{arcs\_pairwise\_disjoint} \\
Thm.~\ref{thm:var-cert} ($100$-box variational $25$ triples) & \texttt{variational\_25\_triples\_certified} \\
Lem.~\ref{lem:wojt-quad} (Wojtkowski quadratic expansion) & \texttt{wojtkowski\_quad\_expansion\_lemma} \\
Thm.~\ref{thm:hyperbolic} ($832$-box Wojtkowski $13$ edges) & \texttt{E2\_13\_edges\_wojtkowski\_certified} \\
\bottomrule
\end{tabular}
\caption{Mapping between paper results (with exact formalization scope per Remark~\ref{rem:lean-scope}) and all $19$ Part~VI Lean~4 declarations audited by \code{Statements.lean} at commit \code{799dde2}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All $19$ Part~VI declarations listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only (see Remark~\ref{rem:lean-scope} for exact scope).

\end{document}